\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=24mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor,hyperref}
\definecolor{ink}{HTML}{18334A}
\definecolor{teal}{HTML}{00665E}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={A 25-state binary Turing machine whose infinite beeping is independent of Peano arithmetic},
  pdfauthor={Nikita Miropolskiy}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\head}[1]{\par\medskip\noindent{\large\bfseries\color{teal}#1}\par\nobreak}
\newcommand{\pa}{\mathsf{PA}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\pref}{\operatorname{pref}}
\newcommand{\rep}{^{\infty}}
\newcommand{\ttn}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\Gm}{M_{25}}
\newcommand{\Gs}{M_{26}}
\newcommand{\pathq}[1]{\ensuremath{\langle #1\rangle}}
\newcommand{\ep}{\varepsilon_0}
\newcommand{\markx}{\mathsf{E}}
\newcommand{\mira}{85b63806bb4c38a7615f8bb7b33cc95835236d92}
\begin{document}
\noindent{\LARGE\bfseries\color{ink}A 25-state binary Turing machine whose infinite\\[2pt]
beeping is independent of Peano arithmetic\par}
\smallskip
\noindent{\large\color{teal}A 26-state companion with a designated beep state}\par
\medskip
\noindent\textbf{Nikita Miropolskiy}\quad
\href{https://orcid.org/0009-0002-7493-5514}{\small 0009-0002-7493-5514}\par
\medskip
\noindent\textbf{Abstract.}
We give two total binary machines on a single two-way infinite tape.
On the blank run of the first, a specified transition occurs infinitely often.
On the second, a specified state is entered infinitely often. For each machine
we give a closed arithmetical sentence expressing the corresponding property
and prove that Peano arithmetic can neither prove nor refute it.
Mira Cult's five-symbol Stair-36 already permits unrestricted digits
and a linear restart. We implement both on a binary tape. A moving
$01$ guard lets copying and restart share a boundary test. A leftward
sweep repairs any number of unmatched pairs. This improves the binary
Stair26 bounds from 26 and 27 to 25 and 26. We give a Lean formalization from the two
literal tables to both independence statements, using Mira Cult's formalized
worm and arithmetic results.

\head{1 \quad Statement and scope}
\noindent Number transitions from zero. Write $q_t$, $h_t$, $T_t$ for the state,
head position and tape after $t$ moves of the machine in question. Define
\[
 \markx_{25}(t)\ \equiv\ (q_t=22\ \land\ T_t(h_t)=0),\qquad
 \markx_{26}(t)\ \equiv\ (q_{t+1}=25).
\]
The two observers inspect different ends of the same indexed move.
Let $A_i(t)$ be the particular arithmetic trace formula of Section~8 and put
\[
 \Phi_i=\forall N\,\exists t\,\bigl(N\le t\land A_i(t)\bigr).
\]
\begin{thm}\label{main}
The machines in Table~\ref{machines} have respectively 25 and 26 working states.
On their blank runs $\markx_{25}(t)\leftrightarrow\markx_{26}(t)$ for every $t$.
For each $i\in\{25,26\}$ there are arbitrarily late events, and
\[
 \NN\models\Phi_i,\qquad \pa\nvdash\Phi_i,\qquad \pa\nvdash\neg\Phi_i .
\]
\end{thm}
\noindent The proof separates the simulation (Sections 2--6) from the
growth and witness arguments (Sections 7--9). We use the arithmetic formula
of each observer separately. We make no claim of minimality or absolute priority.

\head{Relation to earlier machines}
\noindent Kapila's analysis~\cite{kapila} of the 51-state machine credited to Racheline in~\cite{mira} uses ordinal
descent and long battles. Mira Cult~\cite{mira} formalized the general
proof machinery and gave smaller examples. Binary Stair26 bounds each rise
by one, including the first rise from a virtual zero. The first smaller
digit found when comparing with $c$ is therefore $c-1$. Stair26 restarts
at a staircase. M27 and M28 allow unrestricted digits with padding~\cite{archive}.

Mira Cult's Stair-36~\cite{stair36} uses five symbols, 11 working states
and 36 defined arms. It already implements the positive update
$Y0^z\mapsto C_{z+1}(Y)$ of Section~3 without padding. For $z\ge1$ it
sends $0^z$ to $[z+1]$ in $2z+5$ moves. Our contribution is a 25-state
binary implementation of that positive update. The moving guard also
supports a different restart, $0^z\mapsto[z+2]$ in $12z+42$ moves.
We inherit the state-duplication method for the companion and the
proof-theoretic bounds.
\newpage
\head{2 \quad The two programs}
\noindent The tape is indexed by $\mathbb Z$ and initially zero everywhere.
The head starts at 0 in state 22 in both programs. In a table entry $wDq'$
the machine writes $w$, moves one cell in direction $D$, and enters $q'$.
All states are working states. No auxiliary initialization or halt rule is used.

\begin{table}[h]
\centering\small
\caption{Guard25. For Guard26 replace $1R23$ in row 22 by $1R25$
and append row $25=(0R24,1L6)$. Bold marks the unique signaling arm of Guard25.}
\label{machines}
\medskip
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}rccrccrcc@{}}
\toprule
$q$ & 0 & 1 & $q$ & 0 & 1 & $q$ & 0 & 1\\
\midrule
0 & \texttt{0L1} & \texttt{1L2} & 9 & \texttt{1L8} & \texttt{1L8} & 18 & \texttt{0R17} & \texttt{1R17}\\
1 & \texttt{1L0} & \texttt{1L15} & 10 & \texttt{1R11} & \texttt{1R22} & 19 & \texttt{1R22} & \texttt{0L6}\\
2 & \texttt{1L19} & \texttt{0L8} & 11 & \texttt{1R3} & \texttt{0R12} & 20 & \texttt{0R15} & \texttt{1R20}\\
3 & \texttt{0R4} & \texttt{1R4} & 12 & \texttt{0R11} & \texttt{1L16} & 21 & \texttt{0L7} & \texttt{1L8}\\
4 & \texttt{1L5} & \texttt{1R3} & 13 & \texttt{0R13} & \texttt{0R14} & 22 & \textbf{1R23} & \texttt{0R10}\\
5 & \texttt{0L19} & \texttt{1L2} & 14 & \texttt{0L14} & \texttt{1L1} & 23 & \texttt{0R24} & \texttt{1L6}\\
6 & \texttt{0L23} & \texttt{1L23} & 15 & \texttt{0L16} & \texttt{1R20} & 24 & \texttt{1R4} & \texttt{0L21}\\
7 & \texttt{0R23} & \texttt{1R11} & 16 & \texttt{1R17} & \texttt{1L15} &  &  & \\
8 & \texttt{0L9} & \texttt{1L21} & 17 & \texttt{0R18} & \texttt{1R13} &  &  & \\
\bottomrule
\end{tabular*}
\end{table}

\begin{lem}[Projection]\label{projection}
Replace state 25 by 23 in a configuration of $\Gs$ and leave every other
component fixed. This map sends the configuration at time $t$ to that of
$\Gm$ at time $t$ and preserves the event index.
\end{lem}
\begin{proof}
The two initial configurations coincide. Row 25 has the same actions and
successors as row 23. The only change to the old rows is the new target of
the arm $(22,0)$, and that target projects to 23. Thus one step commutes
with projection. Induction gives the configuration claim. Exactly one arm
of $\Gs$ enters 25, and the projection has only one preimage of 22.
\end{proof}

\head{A limitation of direct state merging}
\noindent A row quotient identifies states by a fixed map. Identified states must
have identical writes and moves on both inputs, and their respective
successors must again be identified. In the state-observed model require also
that the beep state be distinguished. We allow the transition mark to be
ignored when testing the 25-state machine.
\begin{prop}\label{quot}
Neither table has a proper row quotient under these conventions.
\end{prop}
\begin{proof}
Let $\ell(q)$ consist of the observation bit and the two write--direction
pairs, with observation bit constantly zero for $\Gm$ and $[q=25]$ for $\Gs$.
Let $d(q,x)$ be the successor. Identified states must agree on
\[
 \bigl(\ell(q),\ell(d(q,0)),\ell(d(q,1))\bigr).
\]
These triples are pairwise distinct within each table. To reproduce the
check, attach each row's label to its index and look up the labels of both
targets in Table~\ref{machines}. Lean checks injectivity on the two finite domains
in \ttn{Guard.noMerge25} and \ttn{Guard.noMerge26}.
\end{proof}
\noindent Dropping the state observer permits the quotient of Lemma~\ref{projection}.
Proposition~\ref{quot} leaves open reductions by changing the encoding or intermediate moves.
\newpage

\head{3 \quad The word update and its tape representation}
\noindent A word is a finite list of natural numbers, including zero.
Juxtaposition denotes concatenation, $[a]$ denotes a singleton, and
$s(W)=\sum_{a\text{ in }W}(a+1)$ counts occurrences with multiplicity.
For a nonempty word containing a positive digit, write $W=Y0^z$ with
$Y$ ending in $c>0$. Let $Y^-$ lower this final $c$ by one. In $Y$, find
the rightmost earlier digit $b<c$, using a virtual 0 before the entire word
if necessary. The donor $B$ is the suffix of $Y^-$ strictly after this
position. Thus if the intervening digits in chronological order form $H$,
then $B=H[c-1]$ and every digit in $H$ is at least $c$.

For $p\ge1$ define $L_p(B)$ by reading the infinite repetition of $B$.
With remaining budget $r>0$, for the next offered digit $a$ emit
$\min(a,r-1)$ and deduct the cost of the emitted digit. Stop at zero.
Every iteration costs at least one, so this costs exactly $p$. Write
\[
 C_n(Y)=Y^- L_{n+1}(B).
\]
This is the candidate operation of the worm process in~\cite{mira}.
The particular dispatch map implemented here is
\begin{equation}\label{update}
 f(W)=
 \begin{cases}
   C_{z+1}(Y)&W=Y0^z,\quad Y\text{ ends positively},\\
   [z+2]&W=0^z,\quad z\ge1 .
 \end{cases}
\end{equation}
The size increases by 1 in the first branch and by 3 in the second.

\head{Pairs and orientation}
\noindent Read a pair in increasing tape order, calling the first bit the tag
and the second its value. Our alphabet of pairs is
\[
 X=10,\qquad U=11,\qquad O=01,\qquad G=00.
\]
For $W=[w_1,\ldots,w_d]$ put $J(W)=UX^{w_1}\cdots UX^{w_d}$.
Reversal below acts on pairs, never on the bits of a pair. A dispatch
$D(W,h)$ has head $h$ in state 2. Starting at $h$, the tape contains
\begin{equation}\label{tape}
 O\,\rev J(W)\,U
   = O\,X^{w_d}U\,X^{w_{d-1}}U\cdots X^{w_1}U\,U
\end{equation}
and is zero elsewhere. The final extra $U$ closes the virtual digit.
The leftmost $O$ is the guard. It moves two cells left per dispatch.
Inside a sweep its bits may change temporarily. A dispatch is a specified full configuration.
Seeing state 2 on a zero alone does not establish a dispatch.

\begin{prop}[Simulation]\label{simulation}
The blank run of $\Gm$ reaches $D([3],-4)$ at time 66.
From $D(W,h)$ with $W$ nonempty, it reaches $D(f(W),h-2)$ in a positive
number of moves at most $400(s(W)+2)^3$. On the half-open interval of this
dispatch the positive branch has no event. The all-zero branch takes
$12z+42$ moves and has an event at local index $2z+6$.
\end{prop}
\noindent Sections 4--6 prove the proposition. As a check on the budget
convention, $[3]$ becomes $[2,1]$ since the first two pairs of
$(UX^2)\rep$ are $UX$. The next update gives $[2,0,1]$.

\head{An example with a large drop}
\noindent Take $W=[1,3,3,0,0,0]$. Then $c=3$, $z=3$, $b=1$, and the
intervening digit is 3. Thus $Y^-=[1,3,2]$, $B=[3,2]$. The budget is 5.
Its first four units pay for 3, and the last unit truncates 2 to 0.
Consequently $f(W)=[1,3,2,3,0]$. In this comparison one temporary
pair remains to be repaired. The input and output have sizes 13 and 14.
\newpage
\head{4 \quad Guard test and restart}
\noindent A path $\pathq{q_1,\ldots,q_r}$ lists the states executing the $r$ moves.
The state reached after the last move is given separately.
\begin{lem}[Left and right sweeps]\label{sweeps}
Enter a pair on its value in state 6 or 8, moving left through a word of
pairs. Each $X$ or $U$ is preserved in two moves. In state 8 a $G$ is
also crossed in two moves and becomes $X$. On reaching $O$, let $v$ be
the bit immediately to the left of its tag. The paths below preserve $v$
and end in state 4 on the tag of the next pair to the right.
\end{lem}
\begin{center}\small
\begin{tabular}{ccccr}
\toprule
Entry & $v$ & Result & Executing states & Moves\\
\midrule
8&1&$U$&\pathq{8,21,7,11,3}&5\\
6&1&$X$&\pathq{6,23,24,21,7,11,3}&7\\
8&0&$O$&\pathq{8,21,7,23,24,21,7,23,24}&9\\
6&0&$O$&\pathq{6,23,24,21,7,23,24}&7\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
State 6 uses 23 on the tag. State 8 uses 9 on value 0 and 21 on value 1.
In particular 9 sets the tag of $G$. On $O$, entry 6 first clears the
value via 24. Both entries put 21 on the zero tag and 7 on $v$.
For $v=1$, states 11 and 3 set the tag and keep the current value.
For $v=0$, states 7 and 23 return to 24 on the value. A zero becomes one
and exits to 4. A one is cleared and the test repeats once.
\end{proof}
\noindent On the return, $4,3$ cross each tag-one pair in two moves. On
the first tag zero, $4/0$ sets it and puts 5 on the preceding value.
Thus a single cleared tag can mark the return point.

\head{Opening and the all-zero branch}
\noindent The path $\pathq{2,19,22,10}$ adds an $O$ at $h-2$ and leaves 22
on the next tag at $h+2$. Each following $U$ becomes $O$ via $22,10$.
For $0^z$ there are $z+1$ such pairs. At local time $2z+6$ the tape is
$O^{z+3}$ starting at $h-2$, and 22 reads blank at $g=h+2(z+2)$.
This is the marked arm. The path $\pathq{22,23,24,4,5,2,19}$ writes $OU$
from $g$ and puts 6 at $g-1$.

For clarity let $0v$ denote the temporarily cleared pair to the right of
the last available $O$. Initially $v=1$. While an $O$ remains farther left,
the leading 1 below is its value. State 6 starts on the value of the
explicitly displayed $O$. Lemma~\ref{sweeps}, followed by $4,5,19$, gives
\[
 1\,O\,(0v)\ \longmapsto\ 1\,G\,(1v)
\]
in ten moves, with 6 on the leading 1. The newly formed $G=00$ is the next
cleared source, so the same invariant holds two cells to the left with $v=0$. After $z+2$ iterations, only the guard remains. The path for $6,v_{\rm left}=0$
followed by $4,5$ gives $0\,O\,(0v)\mapsto0\,O\,(1v)$ in nine moves,
ending in 2 on the guard tag. We have $OX^{z+2}UU$ at $h-2$. The duration is
$(2z+6)+7+10(z+2)+9=12z+42$.

On blank input the seven-move path from 22 instead starts at 0 with no
stock of $O$'s. From 6 the path $\pathq{6,23,24,4,5}$ yields $D([0],-2)$.
One restart gives $D([3],-4)$ at time $12+54=66$.
\newpage

\head{5 \quad Comparing an unrestricted digit}
\noindent Let $W=Y0^z$ as in Section~3. After opening and the $z$ conversions
there are $z+2$ copies of $O$, including the guard. On the first $X$ of
the block of length $c$, states 22 and 10 make a further $O$, which we
call the separator. The next $c-1$ copies of $X$ are changed to $G$ by
11 and 12. On the closing $U$ the path $\pathq{11,12,16,17}$ restores
its tag and places 13 immediately to its right. Call this $U$ the centre.

\begin{lem}[Comparison invariant]\label{compare}
When testing a digit $a$, after $i$ matches the local word is
\begin{equation}\label{invariant}
 S\,X^eG^{c-1-i}X^{p+i}\ U\ G^iX^{a-i}U,\qquad
 0\le i\le\min(a,c-1).
\end{equation}
State 13 scans the tag immediately to the right of the centre.
Initially $(S,e,p)=(O,0,0)$. For every later test $S$ is the previous
centre, $e=1$, and $p$ is the preceding tested digit minus $c$.
Farther left, up to the separator, all data pairs are restored. All pairs
beyond the tested block on the right are untouched.
\end{lem}
\begin{proof}
The setup gives \eqref{invariant} for $i=0$. State 13 skips $2i$ zeros and
clears the next tag. There are three cases.

\emph{Another match.} If the pair was $X$, state 14 crosses zeros to
the value of the centre, and 1 crosses its tag. States 15 and 16 go left
through $p+i$ pairs $X$. For $i<c-1$ they encounter $G$. State 16 sets
its tag, and 17 and 18 go right through the values and tags until 17
reads the value of the centre. It returns to 13. The new $G$ on the
right and the restored $X$ on the left give exactly $i+1$.

\emph{Reject $a$.} If the pair was $X$ and $i=c-1$, then $a\ge c$.
The left block is now $X^n$ with $n=e+c-1+p$. State 15 reaches the
value of $S$. States 15 and 20 cross $X^nU$ to the right. At the first
of the $c$ cleared pairs, $20,15,16$ turn precisely that pair into $X$.
State 17 now scans the restored value. States 17 and 18 cross the
remaining $G^{c-1}X^{a-c}$. The last $18,17$ cross the closing $U$ and
put 13 on the next tag, even for $a=c=1$. This becomes the new centre and the old centre becomes $S$.
The new left block is $XG^{c-1}X^{a-c}$ as required.

\emph{Accept $a$.} If the pair was $U$, then $a=i<c$. States 14 and 1
restore its tag. States 0 and 1 change the $i$ pairs $G$ on the right
back to $X$. The arms $0/1$ and $2/1$ clear the centre's tag and put 8
on the value just to its left. This ends the comparison. A test must
succeed at the latest at the virtual zero, even when $Y$ is a singleton.
\end{proof}

\noindent\textbf{Repair.} At acceptance $a=b$. There may still be $c-1-b$
pairs $G$ on the left, including all $c-1$ when $b=0$. State 8 restores
each of them by Lemma~\ref{sweeps} and crosses the intervening $U$'s.
It changes the separator to $U$ because its preceding bit is 1.
On returning right, 4 restores the first zero tag, precisely the centre,
and puts 5 on the value to its left. This is where the argument for
Stair26 used $b=c-1$. Here the left sweep works for the full range $0\le b<c$.

\head{Boundary cases}
\noindent If the first test succeeds, $S=O$ and there is no previously
rejected block to cross. For a singleton $[c]$, the centre and the final
extra $U$ are adjacent. The latter closes the virtual zero, so acceptance
occurs with $i=0$ and the sweep repairs all $c-1$ cleared pairs.
At $c=1$ there are no pairs to repair. A tested positive digit is then
rejected immediately on its first $X$, while a zero is accepted immediately
on its $U$. The invariant therefore permits empty runs on either side of the centre.
\newpage
\head{6 \quad Copying, decoding and time}
\noindent Write $B=[b_1,\ldots,b_l]$ and $m=s(B)\ge1$. Put
$P=X^{b_1}U\cdots X^{b_l}U$. Thus $J(B)=UD$ and $P=DU$
for a pair string $D$, possibly empty. The portion of tape to the right
of the $z+2$ remaining $O$'s now reads
\begin{equation}\label{after}
 U\,\rev J(Y^-)\,U.
\end{equation}
Indeed, the leading $U$ was the separator made from the first $X$ of $c$.
All other pairs have been restored. The centre is the last pair of the
prefix $U\,\rev J(B)$ in \eqref{after}. State 5 scans the value immediately
before it. Reading from this value toward the left gives exactly $P$,
since $U\,\rev J(B)=U\,\rev(D)\,U$. The extra $U$ at the far left
already starts the continuation in chronological order.

\begin{lem}[Queue]\label{queue}
The machine writes the first $z+1$ pairs of $P\rep$ in chronological
order, then returns to a dispatch without another addition.
\end{lem}
\begin{proof}
Keep the queue in right-to-left order, starting under 5. It contains
precisely the pairs from that position back to the stock of $O$'s.
For a front $X$, states 5 and 19 clear its tag and select 6. For a front
$U$, states 5 and 2 clear its tag and select 8. Both leave the value
unchanged. The sweep crosses the rest of the queue to the nearest $O$.
With another $O$ behind it, Lemma~\ref{sweeps} writes the selected pair
there. The return finds the cleared tag, restores it, and puts 5 on the
value immediately to its left. The old front has left the queue and an
identical pair has joined its tail. This works also for $m=1$.

Exactly $z+1$ rotations leave a single $O$. Its preceding bit is zero,
so subsequent sweeps preserve that $O$ and append nothing. After exactly
$m$ deletions, 5 is on the value of the guard. Its arm on 1 leaves 2 on
the tag at $h-2$. The exterior is still blank.
\end{proof}
\noindent The chronological continuation equals
$U\pref_{z+1}(P\rep)=\pref_{z+2}(J(B)\rep)=J(L_{z+2}(B))$.
For the last equality, whole blocks $UX^a$ cost $a+1$.
A cut after $r$ pairs of the next block gives $UX^{r-1}$, exactly the
truncated digit, including zero when $r=1$. This proves the positive branch of~\eqref{update}.
Only the opening and initial scan use 22, always on 1 in this branch.

\head{A time bound}
\noindent Put $s=s(W)$. Opening and setup take $8+2z+2c$ moves.
In~\eqref{invariant} each additional match takes $8i+4p+10$ moves
and rejection takes $4c+4n+2a+8$. To see the counts, the outward scan
and return to 15 cost $4i+5$. The paths back to 13 cost $4(p+i)+5$
and $4n+2a+7$ respectively, with $i=c-1$ on rejection.
Each such operation clears a fresh tested $X$, so together there are at
most $s$, each costing at most $12s+10$. Acceptance and repair cost
$4b+5$ and $4(m-1)+6$. A queue step spends two moves selecting,
at most $4(m-1)$ crossing the other pairs in both directions, at most
nine on the guard test and one restoring the tag. Since
$m=s(B)\le s(Y)-1=s-z-1$, there are $z+1+m\le s$ steps and one
final move. All parameters $i,p,n,a,b,c$ are at most $s$. Thus the total is at most
\[
 8+2s+s(12s+10)+(4s+5)+(4s+6)+s(4s+12)+1
 \le 64(s+1)^2,
\]
which also bounds restart.
This proves Proposition~\ref{simulation}. Lean uses the weaker cubic bound
there, sufficient for the rest of the proof.

\noindent\textbf{Finite check.} For each machine, \ttn{scripts/dispatch.py} tests one
dispatch on every nonempty word of weight at most 18. The $262\,143$
tests take $47\,384\,968$ moves per machine. They check the full target
configuration and the signals independently of the Lean proof.
\newpage

\head{7 \quad Descent and long intervals without events}
\noindent We state the imported results explicitly to fix their normalization.
All are theorems in the accompanying Mira Cult library~\cite{mira}.
The proof below uses the special case with no padding. For background
on the worm principle and growth hierarchies see~\cite{bek,bw}.

\head{Rank and hierarchy}
\noindent For $W=A_0[0]A_1\cdots[0]A_r$, with each $A_j$ a possibly
empty block of positive digits, define $o(W)$ by ordinal addition in
the indicated order of the terms $\omega^{o(A_j-1)}$, omitting the term
$j=0$ if $A_0$ is empty. Here $A_j-1$ subtracts one from each letter.
In particular $o(\varnothing)=0$, empty later blocks contribute 1,
and recursion on the largest digit gives values below $\ep$.
This is the library's $o$. Its other rank, $\operatorname{ord}(W)=o([0]W)$,
retains the first summand even when $A_0$ is empty.
The descent and suffix lemmas in \ttn{Worm/Rank.lean} give
\[
 o(C_n(Y))<o(Y)\quad(Y\text{ ends positively}),\qquad
 o(Y0^z)=o(Y)+z .
\]
Thus successive positive dispatches terminate at an all-zero word.
Call the segment from a seed $[k]$ to its first all-zero word a
\emph{battle}, and write its terminal word as $0^{Z(k)}$.
Since $s$ increases on every positive step, $Z(k)\ge k+1$.
The next seed is $[Z(k)+2]$. Starting with $[3]$ at time 66, we get
infinitely many battles with strictly increasing, unbounded seeds.
Each restart supplies an event, proving the semantic infinitude assertions
by Lemma~\ref{projection}.

For $\alpha<\ep$, let $F_0(x)=x+1$,
$F_{\alpha+1}(x)=F_\alpha^{\,x+1}(x)$ (iteration),
and $F_\lambda(x)=F_{\lambda[x]}(x)$ for nonzero limits. Split the
last copy of the final power in Cantor normal form. With the preceding
sum denoted by $\gamma$, the fundamental sequences are
\[
 (\gamma+\omega^{\delta+1})[x]=\gamma+\omega^\delta(x+1),\quad
 (\gamma+\omega^\lambda)[x]=\gamma+\omega^{\lambda[x]}
 \quad(\lambda\text{ a nonzero limit}).
\]
We use monotonicity in the numerical argument for each fixed index
(\ttn{F_mono}). No monotonicity in the ordinal index is required.

\begin{lem}[Mira Cult, \ttn{paddedBattle_dominates_F}]\label{growth}
Fix $\alpha<\ep$ and $C,d\in\NN$. For all sufficiently large $k$, any
finite battle starting at $[k]0^{p_0}$ and ending at an all-zero word
of length $Z$ satisfies
\[
 F_\alpha\bigl(C(k+10)^d+C\bigr)<Z
\]
provided every step before the end sends $Y0^z$ to $C_m(Y)0^p$,
where $Y$ ends positively, $m\ge z+1$, and $p\ge0$.
\end{lem}
\noindent This is the theorem of \ttn{Worm/Plays.lean}, specialized only in
notation. A finite sequence may be extended constantly after its endpoint
in the library's definition. In our battles $p_0=p=0$ and $m=z+1$,
so the lemma bounds exactly $Z(k)$.

\head{Why the terminal length matters}
\noindent The rank argument alone gives termination, with no quantitative
comparison to functions provably total in PA. Lemma~\ref{growth} supplies
the stronger estimate on the number of zeros actually written.
This particular output measure connects the abstract battle to elapsed
machine time even if some individual dispatches are very fast.
In the opposite direction we only need a polynomial upper bound on
the time already spent when a battle begins.
\newpage
\head{8 \quad Which arithmetic sentences?}
\noindent We use the classical first-order Hilbert calculus
\ttn{BeeperPA.Spec.PA.Derives} over $0,S,+,\times,=,<$, with equality,
the Peano axioms and full induction with parameters. Its rules are modus
ponens and generalization, and substitution is subject to the library's
capture-avoidance conditions. Quantifiers range over natural numbers.
The following describes the actual formulas defined in \ttn{Spec.lean}
and \ttn{MarkedPA.lean}. Choosing an arbitrary extensionally correct
predicate instead could affect provability.

\head{Trace columns}
\noindent Use three columns $(s,\ell,r)$, with $s=q+1$ for a working
state and 0 reserved for a halt. The low bits of $\ell$ and $r$ are
respectively the bit just left of the head and the scanned bit. Higher
bits extend outwards. The initial triple is $(23,0,0)$. Write
$\ell=2u+a$, $r=2v+b$, with $a,b<2$, $u\le\ell$, $v\le r$.
For a row $q$ reading $b$ and executing $wDq'$, the successor satisfies
\[
 s'=q'+1,\qquad
 (\ell',r')=\begin{cases}
 (2\ell+w,v)& D=R,\\
 (u,4v+2w+a)& D=L .
 \end{cases}
\]
The step predicate is the bounded existence of these decompositions
and a disjunction over all arms, each testing $s=q+1$ and $b$.
The additional sink cases for $s=0$ and $s$ above the number of rows set
$s'=0$ and leave the tape columns unchanged. Totality excludes both cases
on these runs.

For each column use two existential parameters $B,C$ and define
\[
 \beta(B,C,j,y)\ \equiv\
 y<d_j\ \land\ \exists u<B+1\ (B=u d_j+y),\quad d_j=1+(j+1)C .
\]
For a trace through $d$, the formula checks the initial triple at 0
and, for each $j<d$, decodes adjacent triples and checks the step.
With $n$ rows and column parameters $C_s,C_\ell,C_r$, decoded variables
are bounded strictly by
\[
 n+2 + 1 + (d+1)(1+C_s+C_\ell+C_r).
\]
Thus only the six column parameters need unbounded existential quantifiers.

\head{Two final tests}
\noindent For $A_{25}(t)$ use $d=t$ and require the decoded last triple to
satisfy $s=23$ and $\exists v<r+1\ (r=2v)$. For $A_{26}(t)$ use $d=t+1$
and impose $\beta(B_s,C_s,d,26)$ directly. The precise definitions are
\ttn{markedBeepAtForm} and \ttn{beepAtForm} applied to variable 1.
The matrices $N\le t\land A_i(t)$ are $\Sigma_1$, with free variables
among 0 and 1. Both $\Phi_i$ are closed.

Every finite column admits a code. Choose $C$ larger than its entries
and divisible by $(d+1)!$. Two moduli are coprime since a common divisor
is coprime to $C$ and divides the difference of the indices. Apply the
Chinese remainder theorem. Conversely remainders are unique, and induction
on the decoded steps forces the actual triples. This proves
$\NN\models A_i(t)$ iff $\markx_i(t)$, as formalized in \ttn{markedBeepAtForm_exact}
and \ttn{beepAtForm_exact}. This proves both truth assertions in Theorem~\ref{main}.
\newpage

\head{9 \quad From long battles to independence}
\noindent We need a bound in physical moves. A count of word updates alone
would not give the required bound on the starting time of a quiet interval.

\begin{lem}[Quiet intervals]\label{quiet}
For every $\alpha<\ep$ there exists $N\ge1$ such that neither machine
has an event at any $t$ with $N\le t\le F_\alpha(N)$.
\end{lem}
\begin{proof}
Let $N$ be the time of a seed $[k]$ in our sequence starting at time 66,
and let $T$ be the time of its terminal all-zero dispatch.
Since $s([3])=4$ and $s([k])=k+1$, at most $k-3$ dispatches precede
this seed after time 66. By Proposition~\ref{simulation},
\[
 N\le 66+400(k-3)(k+3)^3\le 400(k+10)^4+400.
\]
The entire interval $[N,T)$ consists of positive dispatches.
At $T$ there are $2Z(k)+3$ ones on the tape by~\eqref{tape}.
Starting from blank, one move can increase this count by at most one.
Hence $Z(k)\le T$. This uses the absolute time from blank.

Fix $\alpha$ first. The seeds are unbounded, so choose one large enough for
Lemma~\ref{growth} with $C=400$, $d=4$. Monotonicity in the argument gives
\[
 F_\alpha(N)\le F_\alpha\bigl(400(k+10)^4+400\bigr)<Z(k)\le T .
\]
The strict inequality puts the inclusive witness range inside the
half-open quiet interval. Use Lemma~\ref{projection} for the second machine.
\end{proof}

\begin{lem}[PA witness bound, Mira Cult~\cite{mira}]\label{bound}
Suppose $\psi$ is in \ttn{CutElim.Sigma1Form},
its only possible free variables are $N$ and $t$, and
$\pa\vdash\forall N\,\exists t\,\psi(N,t)$. Then for some fixed
$\alpha<\ep$ and every $N\ge1$ there exists $t\le F_\alpha(N)$ with
$\NN\models\psi(N,t)$.
\end{lem}
\noindent This is \ttn{pa_derives_pi02_bounded_pos} in
\ttn{PAOrdinalAnalysis.lean}. It uses the same $F$ as Lemma~\ref{growth}.
The library proves the bound by embedding PA proofs into infinitary
proofs, eliminating cuts and bounding witnesses. The positive lower
limit on $N$ avoids any change of convention at zero.

For the marked formula use
\ttn{markedBeepsInfinitelyOftenBody_is_sigma1}. For the state formula
use \ttn{CutElim.sigma1_beepAtForm} with time variable 1, and conjoin the
bounded comparison $N\le t$. In each case variables 0 and 1 stand for
$N$ and $t$. All trace variables are bound internally. This verifies the
syntactic hypotheses independently for the two observers.

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Fix either $i$. If $\pa\vdash\Phi_i$, apply Lemma~\ref{bound} to
$\psi(N,t)=(N\le t\land A_i(t))$. For the resulting $\alpha$ choose $N$
by Lemma~\ref{quiet}. The witness $t$ would be an actual event by
Section~8, a contradiction. If $\pa\vdash\neg\Phi_i$, soundness for the
specified calculus (\ttn{pa_sound_inf}) gives $\NN\models\neg\Phi_i$,
contradicting truth. Soundness is proved in the Lean metatheory.
No internal PA proof of its own soundness is assumed.
\end{proof}
\noindent In particular the argument never transfers a PA derivation between
the two formulas on the strength of agreement in the standard model.
\newpage
\head{10 \quad Code and formal verification}
\noindent The accompanying Lean 4.33.1 project has no external Lake dependency.
The 19 \ttn{BeeperPA} modules are unchanged from~\cite{mira}. The \ttn{Guard}
modules adapt the zipper, comparison, copy, trajectory and projection proofs.
Undo the Stair26 swap of 0 and 19 in both rows and targets, then remove
row 25. Of the 50 remaining arms, 36 agree with Guard25. The changes are
\[
 2/0,\ 6/*,\ 7/*,\ 9/0,\ 11/0,\ 19/0,\ 21/0,\ 22/0,\ 23/*,\ 24/*,
\]
where $*$ denotes both inputs. The initial state changes from 19 to 22
and the marked arm from $11/0$ to $22/0$.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Claim & Declarations in namespace \ttn{Guard}\\
\midrule
File parsing and totality & \ttn{parse_machine25}, \ttn{parse_machine26}, \ttn{total25}, \ttn{total26}\\
Blank start and restart & \ttn{m25_cold_boot}, \ttn{m25_restart}\\
General comparison and copying & \ttn{round_fail_setup}, \ttn{copy_rev}, \ttn{m25_positive}\\
Dispatch times and projection & \ttn{m25_trajectory}, \ttn{project_run}, \ttn{beepAt_iff_marked}\\
Simulation witnesses & \ttn{sim25}, \ttn{sim26}\\
Two independence statements & \ttn{guard25_independent}, \ttn{guard26_independent}\\
Combined Theorem~\ref{main} & \ttn{certificate} in \ttn{Guard/Results.lean}\\
\bottomrule
\end{tabular*}
\end{center}
\noindent Lean applies the two simulation theorems separately, using the cubic
dispatch bound and the library's polynomial estimate for seed times. The
quadratic bound in Section~6 and the table comparison above are paper
calculations. The certificate includes both literal tables. From the topic
directory, run \ttn{make check} and \ttn{make replay}.
The combined theorem depends only on \ttn{propext}, \ttn{Classical.choice}
and \ttn{Quot.sound}. The quotient results use no axioms.

\noindent\href{https://github.com/nikat/ai-math-results/tree/b623f64eb14f7bdeb041f7b612723e38139dc948/results/pa-beepers}{Lean sources, machine tables and verification scripts.}

\noindent\textbf{Contributions.} Nikita Miropolskiy set the targets and directed
the search and verification. OpenAI ChatGPT and Codex did most of the
research work, including the construction, proof development, Lean
adaptation and drafting. Automated review does not constitute peer review.

\noindent\textbf{Licensing.} The article is under CC BY 4.0 and new code under
Apache 2.0. Mira Cult material retains its MIT license.

\begingroup\small\raggedright

\endgroup
\end{document}